\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{thmx}{Theorem}

\newtheorem{corx}[thmx]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\IS}{\operatorname{IS}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\title[Monotonicity and rigidity of essential-surface systems]{Monotonicity and Rigidity of Essential-Surface Systems in Knot Exteriors}
\author{Makoto Ozawa}
\address{Department of Natural Sciences, Faculty of Arts and Sciences, Komazawa University, Tokyo, Japan}

\begin{document}

\begin{abstract}
We compare systems of disjoint essential surfaces in two knot exteriors related by a map. First, let $f\colon E(K_1)\to E(K_2)$ be a proper map of non-zero degree between exteriors of non-trivial knots. We show that every system of pairwise disjoint, pairwise non-parallel essential surfaces in $E(K_2)$, closed or bounded, lifts to such a system in $E(K_1)$ with the same number of components, each component mapping to its target with non-zero degree. Consequently the dimension of the essential-surface complex is monotone, slope by slope, under domination. Second, let $\phi\colon G(K_1)\to G(K_2)$ be a non-injective epimorphism with $K_1$ hyperbolic, and let $F$ be an essential surface in $E(K_2)$. We show that $\phi^{-1}(\pi_1F)$ is finitely generated if and only if $K_1$ is fibred and $F$ is a fibre. It follows that the pulled-back Bass--Serre tree of a surface system is never dual to a surface system in $E(K_1)$, and cannot be reached from one by finitely many folds, except in the fibred case. Thus surface systems pull back, but their dual trees do not.
\end{abstract}

\maketitle

\section{Introduction}

For a knot $K\subset S^3$ let $E(K)$ be its exterior and $G(K)=\pi_1(E(K))$. The existence of an epimorphism $G(K_1)\to G(K_2)$ defines a partial order on knot groups, and requiring the epimorphism to preserve peripheral structure gives the order studied by Silver and Whitten \cite{SW}. If $K_1$ is larger than $K_2$, one expects it to be more complicated. Hoste and Shanahan \cite{HS} studied this expectation for boundary slopes, that is, for the \emph{existence} of essential surfaces. Here we study how essential surfaces \emph{coexist}.

The \emph{essential-surface complex} $\EE(K)$ has the isotopy classes of connected, orientable essential surfaces in $E(K)$ as vertices, and a finite set of vertices spans a simplex when the classes have pairwise disjoint representatives. Its symmetries were discussed in \cite{Oz}. An epimorphism should induce a comparison in the opposite direction, from $\EE(K_2)$ to $\EE(K_1)$. We prove two results, one positive and one negative.

\begin{thmx}\label{thm:A}
Let $M$ and $N$ be exteriors of non-trivial knots in $S^3$ and let $f\colon(M,\partial M)\to(N,\partial N)$ be a proper map of non-zero degree. Let $F_1,\dots,F_n$ be pairwise disjoint, pairwise non-parallel, connected, orientable essential surfaces in $N$. Then, after a proper homotopy of $f$, there are pairwise disjoint, pairwise non-parallel, connected, orientable essential surfaces $F_1',\dots,F_n'$ in $M$ such that
\[
 f(F_i')\subset F_i\quad\text{and}\quad \deg(f|_{F_i'}\colon F_i'\to F_i)\neq0\qquad(1\le i\le n).
\]
Moreover $\partial F_i'=\emptyset$ if and only if $\partial F_i=\emptyset$.
\end{thmx}

For closed surfaces in closed manifolds, the corresponding inequality of Haken numbers is stated by Boileau, Rubinstein and Wang \cite[Lemma~4.2]{BRW}; see also Wang's survey \cite{Wa}. Theorem~\ref{thm:A} differs from these results in two ways. Bounded surfaces, and mixed systems of closed and bounded surfaces, are allowed. Moreover the conclusion is not only a numerical inequality: a given system is realized component by component, by maps of non-zero degree.

Hoste and Shanahan \cite[Corollary~2.4]{HS} proved that a peripheral-preserving epimorphism of non-zero degree $d$ carries a strongly detected boundary slope $r$ of $K_2$ to a strongly detected boundary slope $dr$ of $K_1$. Our approach is geometric. It applies to arbitrary boundary slopes and records which surfaces occur simultaneously, but we do not assert that the surfaces obtained are detected by ideal points of character varieties. Section~\ref{sec:cor} contains the consequences for $\EE(K)$, for boundary slopes and for Seifert surfaces.

\begin{thmx}\label{thm:B}
Let $K_1$ be a hyperbolic knot, $K_2$ a non-trivial knot, and $\phi\colon G(K_1)\to G(K_2)$ a non-injective epimorphism. Let $F$ be a connected, orientable essential surface in $E(K_2)$. Then $\phi^{-1}(\pi_1F)$ is finitely generated if and only if $K_1$ is a fibred knot and $F$ is a fibre of $E(K_2)$.
\end{thmx}

No condition on peripheral subgroups is imposed. The first step of the proof, that $\phi^{-1}(\pi_1F)$ is a virtual fibre group if it is finitely generated, is also a case of a theorem of Moon \cite{Moon}; the new ingredient is the passage from there to the tree dual to $F$, and hence to $F$ itself. For a surface system $\Sigma$ let $T_\Sigma$ be its dual Bass--Serre tree, and for a $G(K_2)$-tree $T$ let $\phi^*T$ be the same tree with $G(K_1)$ acting through $\phi$.

\begin{thmx}\label{thm:C}
Let $K_1$, $K_2$ and $\phi$ be as in Theorem~\ref{thm:B}, and let $\Sigma'$ be a non-empty system of disjoint essential surfaces in $E(K_1)$, parallel components being allowed. Then $T_{\Sigma'}\cong\phi^*T$ for some $G(K_2)$-tree $T$ if and only if $K_1$ is fibred and $\Sigma'$ consists of parallel copies of a fibre.
\end{thmx}

\begin{corx}\label{cor:D}
Let $K_1$, $K_2$ and $\phi$ be as in Theorem~\ref{thm:B}, and let $\Sigma$ be a non-empty system of disjoint essential surfaces in $E(K_2)$. Suppose that $K_1$ is not fibred or that some component of $\Sigma$ is not a fibre. Then, for every system $\Sigma'$ of essential surfaces in $E(K_1)$, the tree $\phi^*T_\Sigma$ cannot be obtained from $T_{\Sigma'}$ by a finite sequence of equivariant folds and subdivisions.
\end{corx}

When $\phi$ is induced by a map $f$ of non-zero degree, Theorem~\ref{thm:A} provides surfaces and an equivariant map $T_{f^{-1}(\Sigma)}\to\phi^*T_\Sigma$ (Proposition~\ref{prop:map}). By Corollary~\ref{cor:D}, outside the fibred case this map is not a composition of finitely many equivariant folds and subdivisions.

Finally, Section~\ref{sec:zero} concerns peripheral-preserving epimorphisms that kill the longitude, where degree arguments are unavailable. We explain why the most natural group-theoretic obstruction vanishes there.

\subsection*{Related work} Whether an epimorphism $G(K_1)\to G(K_2)$ implies $g(K_1)\ge g(K_2)$ is a question of Simon; an affirmative answer is announced by S\'anchez-Peralta \cite{SP}. Degree-one maps between knot exteriors are studied in \cite{BBRW}. Theorem~\ref{thm:A} concerns whole systems of surfaces rather than a single norm-minimizing one.

\section{Preliminaries}\label{sec:prelim}

All manifolds are compact and orientable unless stated otherwise, and all maps are piecewise linear. A \emph{proper} map of pairs sends boundary to boundary. Throughout, $M=E(K_1)$ and $N=E(K_2)$ with $K_1$ and $K_2$ non-trivial. Hence $M$ and $N$ are irreducible, aspherical, and have incompressible torus boundary.

A \emph{surface} in $N$ is properly embedded. A connected orientable surface $F$, neither a sphere nor a disc, is \emph{incompressible} if $\pi_1(F)\to\pi_1(N)$ is injective, which by the loop theorem is equivalent to the absence of compressing discs \cite[Lemma~6.1]{He}, and \emph{essential} if it is incompressible and not parallel to a subsurface of $\partial N$. Two disjoint surfaces $F,F'$ are \emph{parallel} if they cobound a region homeomorphic to $F\times I$ with $F\times\{0\}=F$, $F\times\{1\}=F'$ and $\partial F\times I\subset\partial N$. Disjoint isotopic essential surfaces are parallel; see \cite[Section~5, in particular Proposition~5.4]{Wald}. A \emph{system} is a finite union of disjoint connected orientable essential surfaces; it is \emph{reduced} if no two components are parallel. The components of the manifold $N|\Sigma$ obtained by cutting $N$ along a system $\Sigma$ are irreducible and aspherical, and their fundamental groups inject into $\pi_1(N)$.

We use the following standard facts.

\begin{fact}\label{fact:bdry}
An essential surface in $N$ is boundary-incompressible.
\end{fact}
\begin{proof}
Let $D$ be a boundary-compressing disc for $F$, with $\partial D=\alpha\cup\beta$, $\alpha\subset F$ and $\beta\subset\partial N$. The arc $\beta$ lies in an annulus $B$, the closure of a component of $\partial N\smallsetminus\partial F$. If $\beta$ is inessential in $B$, then $\alpha$ together with an arc of $\partial F$ bounds a disc in $N$, hence a disc in $F$ by incompressibility, a contradiction. So $\beta$ joins the two boundary curves of $B$. These come from different components $c_1,c_2$ of $\partial F$: if $\partial F$ were a single curve, the ends of $\beta$ would leave $F$ on opposite sides, whereas $D$ lies on one side of the two-sided surface $F$ near $\alpha$. The frontier of a regular neighbourhood of $B\cup D$ contains a disc whose boundary is the curve in $F$ that cuts off a neighbourhood of $c_1\cup\alpha\cup c_2$. By incompressibility this curve bounds a disc in $F$, so $F$ is an annulus. A boundary-compressible annulus with essential boundary curves in an irreducible, boundary-irreducible manifold is boundary-parallel \cite[Proposition~9.3.9]{Ma}, a contradiction.
\end{proof}

\begin{fact}[{\cite[Theorems~10.2 and 10.5]{He}}]\label{fact:index}
Let $Q$ be irreducible and let $A\subset\partial Q$ be a compact connected incompressible surface, not a disc or a sphere.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\pi_1(A)\to\pi_1(Q)$ is an isomorphism, then $Q\cong A\times I$ with $A=A\times\{0\}$.
\item If $A$ is closed and $\pi_1(A)$ has finite index in $\pi_1(Q)$, then either $Q\cong A\times I$ as in \textup{(i)}, or $Q$ is a twisted $I$-bundle over a closed non-orientable surface with $A=\partial Q$.
\end{enumerate}
\end{fact}

Hempel states these results up to replacing $Q$ by its Poincar\'e associate. This is not needed here, since $Q$ is irreducible and there are no fake $3$-cells by the Poincar\'e conjecture.

\begin{fact}[{\cite[Proposition~3.1 and Corollary~3.2]{Wald}}]\label{fact:product}
Let $S$ be a compact connected orientable surface, neither a disc nor a sphere, and let $G$ be a connected incompressible surface in $S\times I$ with $G\cap(S\times\partial I)=\emptyset$ and with $\partial G$ essential in $\partial S\times I$. Then either $G$ is isotopic to a horizontal surface $S\times\{t\}$, by an isotopy preserving $\partial S\times I$, or $G$ is an annulus parallel into $\partial S\times I$. A connected incompressible surface in $T^2\times I$ with non-empty boundary contained in $T^2\times\{0\}$ is an annulus parallel into $T^2\times\{0\}$.
\end{fact}

Waldhausen considers incompressible surfaces in $S\times I$ whose boundary lies in $S\times\{1\}$, and shows that each component is parallel to a subsurface of $S\times\{1\}$. This gives the last statement directly, since a subsurface of a torus bounded by essential curves is an annulus. For the first statement, choose $\varepsilon>0$ with $\partial G\subset\partial S\times(\varepsilon,1)$ and a homeomorphism $h$ of $S\times I$, isotopic to the identity and fixing $S\times\{0\}$, which carries $(\partial S\times[\varepsilon,1])\cup(S\times\{1\})$ onto $S\times\{1\}$. Then $\partial h(G)$ consists of curves in the collar $C=h(\partial S\times[\varepsilon,1])$ of $\partial S\times\{1\}$ in $S\times\{1\}$, each parallel to a boundary curve. So $h(G)$ is parallel to a connected subsurface $G'$ of $S\times\{1\}$ with $\partial G'=\partial h(G)$. Either $G'$ is an annulus in $C$, and then $G$ is parallel into $\partial S\times I$; or $G'$ is the complement of a collar contained in $C$, and then $G$ is isotopic to a horizontal surface.

If $S$ has boundary, $\pi_1(S)$ is free, so $S\times I$ contains no closed incompressible surface. If finitely many disjoint surfaces are each isotopic to a horizontal one, they cut $S\times I$ into products.

\subsection*{Relative injectivity}

\begin{lemma}\label{lem:rel}
Let $F\subset N$ be an essential surface with non-empty boundary, and let $\gamma$ be a path in $F$ with endpoints in $\partial F$. If $\gamma$ is homotopic in $N$, relative to its endpoints, to a path in $\partial N$, then $\gamma$ is homotopic in $F$, relative to its endpoints, to a path in $\partial F$. In particular both endpoints lie on the same component of $\partial F$.
\end{lemma}

\begin{proof}
Let $DN$ and $DF\subset DN$ be the doubles of $N$ and $F$ along their boundaries, and write $x\mapsto\bar x$ for the reflection.

We first check that $DF$ is incompressible in $DN$. Otherwise, by the loop theorem, there is a compressing disc $D$ for $DF$, which we choose transverse to $\partial N$ with $|D\cap\partial N|$ minimal. Circles of $D\cap\partial N$ are removed using incompressibility of $\partial N$ and irreducibility of $N$. If there are no arcs, $D$ lies in one copy of $N$ and compresses $F$, or $\partial D$ bounds a disc in $F$, which is impossible. If there are arcs, an outermost one cuts off a disc $D_0$ in a copy of $N$ whose boundary is an arc in $\partial N$ together with an arc in $F$. By Fact~\ref{fact:bdry} the latter arc cuts off a disc $D_F$ from $F$. After an innermost-circle argument we may assume that $D_0\cup D_F$ is an embedded disc with boundary in $\partial N$. Since $\partial N$ is incompressible, this boundary bounds a disc in $\partial N$, and since $N$ is irreducible, the resulting sphere bounds a ball. An isotopy across this ball reduces $|D\cap\partial N|$, a contradiction. Hence $\pi_1(DF)\to\pi_1(DN)$ is injective.

The loop $\hat\gamma=\gamma\cdot\bar\gamma^{-1}$ in $DF$ is null-homotopic in $DN$: a homotopy from $\gamma$ to a path $\delta$ in $\partial N$ and its mirror image give a homotopy from $\hat\gamma$ to $\delta\delta^{-1}$. So $\hat\gamma$ is null-homotopic in $DF$.

The decomposition $DF=F\cup_{\partial F}\bar F$ presents $\pi_1(DF)$ as the fundamental group of a graph of groups with two vertices and one edge for each component of $\partial F$; the edge maps are injective because $F$ is not a disc. If the endpoints of $\gamma$ lie on different components of $\partial F$, then $\hat\gamma$ traverses two different edges and is reduced, hence non-trivial, a contradiction. So both endpoints lie on one component $c$. Let $e$ be a path in $c$ from $\gamma(1)$ to $\gamma(0)$ and put $g=[\gamma e]\in\pi_1(F,\gamma(0))$. Then $[\hat\gamma]=g\,\bar g^{-1}$. If $g\notin\pi_1(c)$, then $\bar g\notin\pi_1(c)$ as well, so $g\bar g^{-1}$ is a reduced word of length two and is non-trivial. Hence $g\in\pi_1(c)$, and $\gamma$ is homotopic relative to its endpoints into $c$.
\end{proof}

\subsection*{Products mapping with non-zero degree}

\begin{lemma}\label{lem:cover}
Let $S$ be a compact connected surface, let $Q$ be a compact connected $3$-manifold, and let $A\subset\partial Q$ be a compact connected subsurface. Let $g\colon(S\times I,\partial(S\times I))\to(Q,\partial Q)$ be a proper map of non-zero degree such that $g(S\times\{0\})\subset A$ and $g^{-1}(\inter A)\subset S\times\{0\}$. Then $\pi_1(A)\to\pi_1(Q)$ is surjective.
\end{lemma}

\begin{proof}
Fix $s\in S\times\{0\}$ and $a=g(s)$, and let $H$ be the image of $\pi_1(A,a)$ in $\pi_1(Q,a)$. As $S\times\{0\}\to S\times I$ is a homotopy equivalence, $g_*\pi_1(S\times I,s)\subset H$. Let $p\colon(\widetilde Q,\tilde a)\to(Q,a)$ be the covering with $p_*\pi_1(\widetilde Q)=H$. Then $g$ lifts to $\tilde g$ with $\tilde g(s)=\tilde a$. If $p$ were infinite-sheeted, $\widetilde Q$ would be non-compact, $H_3(\widetilde Q,\partial\widetilde Q)=0$, and $\deg g=0$. So $p$ is finite-sheeted and $\deg g=\deg p\cdot\deg\tilde g$. Hence $\deg\tilde g\ne0$, and $\tilde g$ is surjective.

By the definition of $H$, the inclusion $A\to Q$ lifts to a map $A\to\widetilde Q$ sending $a$ to $\tilde a$. Its image is a component $\widetilde A_0$ of $p^{-1}(A)$ on which $p$ is a homeomorphism, and $\tilde g(S\times\{0\})\subset\widetilde A_0$ by connectedness. If $\deg p>1$, then $p^{-1}(A)$ has another component $\widetilde A_1$. A point of $\inter\widetilde A_1$ has a preimage under $\tilde g$, which lies in $g^{-1}(\inter A)\subset S\times\{0\}$ and is therefore mapped into $\widetilde A_0$, a contradiction. So $\deg p=1$ and $H=\pi_1(Q)$.
\end{proof}

\section{Essential preimages}\label{sec:preimage}

\begin{proposition}\label{prop:normal}
Let $f\colon M\to N$ be a proper map of degree $\delta\neq0$ and let $\Sigma\subset N$ be a reduced system. Then $f$ is properly homotopic to a map, again denoted $f$, such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $p=f|_{\partial M}\colon\partial M\to\partial N$ is a covering of $|\delta|$ sheets, $f^{-1}(\partial N)=\partial M$, and $f$ is a product map near the boundary;
\item $f$ is transverse to $\Sigma$, and every component of $f^{-1}(\Sigma)$ is incompressible;
\item no component of $f^{-1}(\Sigma)$ is boundary-parallel.
\end{enumerate}
In particular every component of $f^{-1}(\Sigma)$ is essential.
\end{proposition}

\begin{proof}
(a) The degree of $f|_{\partial M}$ equals $\delta$. A map between tori of non-zero degree is homotopic to a covering, and the homotopy extends over a collar. Using collars of $\partial M$ and $\partial N$ in which $\Sigma$ is a product, we make $f$ a product map near $\partial M$ and push the image of the rest of $M$ off $\partial N$. The homotopies in (b) can be taken to fix a neighbourhood of $\partial M$ and, after a further push along the collar of $\partial N$, which preserves $\Sigma$, to keep the image of the rest of $M$ off $\partial N$.

(b) This is \cite[Lemma~6.5]{He}; we recall the argument in order to see that $f$ need not be changed on $\partial M$. Make $f$ transverse to $\Sigma$, keeping it fixed on $\partial M$. If some component of $f^{-1}(\Sigma)$ is not $\pi_1$-injective, the loop theorem and an innermost-disc argument give a disc $D$ with $D\cap f^{-1}(\Sigma)=\partial D$ essential in $f^{-1}(\Sigma)$. The loop $f(\partial D)$ lies in a component $F$ of $\Sigma$ and is null-homotopic in $N$, hence in $F$. Since the components of $N|\Sigma$ are aspherical, $f$ can be changed by a homotopy supported near $D$ so that $f^{-1}(\Sigma)$ is surgered along $D$. A sphere component of $f^{-1}(\Sigma)$ bounds a ball in $M$. As the components of $\Sigma$ and of $N|\Sigma$ and $N$ itself are aspherical, $f$ can be redefined on a neighbourhood of the ball, within its homotopy class, so as to remove the sphere and everything inside it. The process terminates after finitely many steps. All homotopies fix $\partial M$. No component is a disc, because $\partial f^{-1}(\Sigma)=p^{-1}(\partial\Sigma)$ consists of essential curves and $\partial M$ is incompressible.

(c) A boundary-parallel component is an annulus or a torus.

\emph{Annuli.} Suppose that a component $A'$ of $f^{-1}(F)$, with $F$ a component of $\Sigma$, is an annulus parallel to an annulus $B\subset\partial M$ with $\partial B=\partial A'$ (Figure~\ref{fig:annulus}). Let $\alpha\subset A'$ and $\beta\subset B$ be spanning arcs with the same endpoints that are homotopic relative to their endpoints in $M$. Then the path $f(\alpha)$ in $F$ is homotopic in $N$, relative to its endpoints, to the path $f(\beta)$ in $\partial N$. By Lemma~\ref{lem:rel}, $f(\alpha)$ is homotopic relative to its endpoints to a path $e$ in a single component $c$ of $\partial F$. Thus $e$ and $f(\beta)=p(\beta)$ are paths in $\partial N$ that are homotopic in $N$, and hence in $\partial N$ because $\partial N$ is incompressible. Lift this homotopy through the covering $p$, starting from $\beta$. We find that $\beta$ is homotopic relative to its endpoints to a lift of $e$, which lies in one component of $p^{-1}(c)$. Hence both endpoints of $\beta$ lie on the same component of $p^{-1}(c)$. But they lie on the two different components of $\partial A'$, which are distinct components of $p^{-1}(\partial F)$. This is a contradiction.

\begin{figure}[t]
\centering
\resizebox{.95\textwidth}{!}{%
\begin{tikzpicture}[>=stealth,line width=.7pt]
\fill[gray!15] (0,0) rectangle (5,-.35); \draw (0,0)--(5,0);
\draw[blue!70!black,line width=1.1pt] (1.2,0) .. controls (1.2,1.9) and (3.8,1.9) .. (3.8,0);
\draw[red!75!black,line width=1.1pt] (1.2,0)--(3.8,0);
\fill (1.2,0) circle(1.6pt) (3.8,0) circle(1.6pt);
\node at (2.5,1.7) {$\alpha\subset A'$}; \node[above] at (2.5,0) {$\beta\subset B$};
\node[below] at (1.2,-.35) {$c_1$}; \node[below] at (3.8,-.35) {$c_2$};
\node[right] at (4.25,.25) {$\partial M$}; \node at (.5,1.6) {$M$};
\draw[->] (5.6,.7)--(6.8,.7) node[midway,above]{$f$};
\begin{scope}[xshift=7.4cm]
\fill[gray!15] (0,0) rectangle (5,-.35); \draw (0,0)--(5,0);
\draw[blue!70!black,line width=1.1pt] (2.5,0)--(2.5,1.9);
\node[right] at (2.5,1.5) {$F\supset f(\alpha)$};
\fill (2.5,0) circle(1.6pt); \node[below] at (2.5,-.35) {$c\supset e$};
\draw[red!75!black,->,line width=1.1pt] (2.62,.13)--(4.8,.13);
\draw[red!75!black,line width=1.1pt,->] (.1,.13)--(2.38,.13);
\node[above] at (1.1,.13) {$f(\beta)$}; \node[right] at (4.8,.3) {$\partial N$}; \node at (.5,1.6) {$N$};
\end{scope}
\end{tikzpicture}}
\caption{A boundary-parallel annulus $A'$ in $f^{-1}(F)$, in cross-section. The arc $\beta$ joins different components $c_1$, $c_2$ of $p^{-1}(c)$, so $f(\beta)$ cannot be homotopic into $c$.}
\label{fig:annulus}
\end{figure}

\emph{Tori.} Suppose that some component is a torus parallel to $\partial M$. If $\Sigma$ has a component $F$ with boundary, then $p^{-1}(\partial F)\neq\emptyset$, and a component $G$ of $f^{-1}(F)$ meeting $\partial M$ lies in the product region $T^2\times I$ between $\partial M$ and the torus. By Fact~\ref{fact:product}, $G$ is a boundary-parallel annulus, which was just excluded. So $\Sigma$ is closed. Closed incompressible surfaces in $T^2\times I$ are horizontal, so among the components parallel to $\partial M$ we may choose $T'$ closest to $\partial M$, and the region $R\cong T^2\times I$ between them has no component of $f^{-1}(\Sigma)$ in its interior. Let $Q$ be the component of $N|\Sigma$ containing $\partial N$. Then $f$ restricts to a proper map $R\to Q$. Only $\partial M$ is mapped to $\partial N$, so its degree is $\delta\ne0$. By Lemma~\ref{lem:cover} with $A=\partial N$, the injection $\pi_1(\partial N)\to\pi_1(Q)$ is surjective, and $Q\cong\partial N\times I$ by Fact~\ref{fact:index}(i). Then the other component of $\partial Q$ is a component of $\Sigma$ parallel to $\partial N$, a contradiction.
\end{proof}

\section{Proof of Theorem \ref{thm:A}}\label{sec:proofA}

Let $\Sigma=F_1\cup\dots\cup F_n$ and let $f$ be as in Proposition~\ref{prop:normal}, of degree $\delta\neq0$.

\subsection*{Choice of the components} Orient $M$, $N$ and $\Sigma$, and orient $f^{-1}(\Sigma)$ so that $f$ preserves the co-orientations. At a regular point the local degree of $f|_{f^{-1}(F_i)}$ equals that of $f$, so
\begin{equation}\label{eq:sum}
 \sum_{F'}\deg(f|_{F'}\colon F'\to F_i)=\delta ,
\end{equation}
where $F'$ runs over the components of $f^{-1}(F_i)$. If $F_i$ is closed, choose a component $F_i'$ with $\deg(f|_{F_i'})\ne0$; it is closed. If $\partial F_i\ne\emptyset$, let $F_i'$ be any component of $f^{-1}(F_i)$ with non-empty boundary. Since $p$ is a covering, all local degrees of $\partial F_i'\to\partial F_i$ have the sign of $\delta$, so $\deg(f|_{F_i'})\neq0$. Each $F_i'$ is essential by Proposition~\ref{prop:normal}, and the $F_i'$ are disjoint.

\subsection*{Set-up for non-parallelism} Suppose that $F_i'$ and $F_j'$ are parallel for some $i\ne j$, and let $P\cong S\times I$ be the region between them. By Fact~\ref{fact:product} and Proposition~\ref{prop:normal}(c), the components of $f^{-1}(\Sigma)$ in $\inter P$ are horizontal. Hence they cut $P$ into products $P_1,\dots,P_m$, where $P_k\cong S\times I$ lies between surfaces $S_{k-1}$ and $S_k$, with $S_0=F_i'$ and $S_m=F_j'$ (Figure~\ref{fig:product}). Let $f(S_k)\subset F_{\nu(k)}$, so that $\nu(0)=i$ and $\nu(m)=j$. Each $P_k$ is mapped properly to a component $Q_k$ of $N|\Sigma$. Recall that the boundary of $Q_k$ consists of copies of components of $\Sigma$ and of the surface $V_k=Q_k\cap\partial N$.

\begin{figure}[t]
\centering
\resizebox{.95\textwidth}{!}{%
\begin{tikzpicture}[>=stealth,line width=.7pt]
\fill[blue!10] (0,1) rectangle (4,2);
\foreach \y/\l in {0/{S_0=F'_i},1/{S_{k-1}},2/{S_k},3/{S_m=F'_j}} {\draw[blue!70!black,line width=1.1pt] (0,\y)--(4,\y); \node[left] at (-.1,\y) {$\l$};}
\draw[red!75!black,line width=1.1pt] (0,0)--(0,3) (4,0)--(4,3);
\node at (2,1.5) {$P_k\cong S\times I$}; \node at (2,.5) {$\vdots$}; \node at (2,2.6) {$\vdots$};
\node[right] at (4.05,2.5) {$\partial S\times I\subset\partial M$};
\draw[->] (4.5,1.5)--(6.6,1.5) node[midway,above]{$f$};
\begin{scope}[xshift=7.4cm]
\fill[blue!10] (0,.7) rectangle (3.6,2.3);
\draw[blue!70!black,line width=1.1pt] (0,.7)--(3.6,.7) (0,2.3)--(3.6,2.3);
\draw[red!75!black,line width=1.1pt] (0,.7)--(0,2.3) (3.6,.7)--(3.6,2.3);
\node at (1.8,1.5) {$Q$}; \node[below] at (1.8,.65) {$A$ (a copy of $F_{\nu(k-1)}$)}; \node[above] at (1.8,2.35) {$B$ (a copy of $F_{\nu(k)}$)};
\node[right] at (3.65,1.5) {$V\subset\partial N$};
\end{scope}
\end{tikzpicture}}
\caption{The product region between two parallel components, and the map on one layer.}
\label{fig:product}
\end{figure}

\subsection*{Bounded surfaces} Suppose first that $\partial S\ne\emptyset$. Choose $k$ with $\nu(k-1)\neq\nu(k)$ and write $P_k\to Q$, $V=V_k$. Here $V$ is a union of annuli. Let $A$ and $B$ be the copies of $F_{\nu(k-1)}$ and $F_{\nu(k)}$ in $\partial Q$ to which $S_{k-1}$ and $S_k$ are mapped; they are distinct.

\emph{The degree of $P_k\to Q$ is non-zero.} Let $y$ be an interior point of a component of $V$ which meets the image of $\partial S\times I$. All preimages of $y$ in $\partial P_k$ lie in $\partial S\times I\subset\partial M$, where $f$ is a covering, so they are non-empty in number and all have the sign of $\delta$ as local degree. Hence $\partial P_k\to\partial Q$ has non-zero degree over the component of $\partial Q$ containing $y$, and this degree equals that of $P_k\to Q$.

It follows that $\partial P_k\to\partial Q$ is surjective. Therefore $\partial Q=A\cup B\cup V$. Moreover every component of $V$ is covered by a component of $\partial S\times I$, which joins $S_{k-1}$ to $S_k$; so every component of $V$ joins $A$ to $B$.

By Lemma~\ref{lem:cover}, $\pi_1(A)\to\pi_1(Q)$ is surjective. It is injective because $\Sigma$ is incompressible. Fact~\ref{fact:index}(i) gives $Q\cong A\times I$ with $A=A\times\{0\}$. The closure of $\partial Q\smallsetminus A$ is $(\partial A\times I)\cup(A\times\{1\})$, and also $V\cup B$. As each component of $V$ is an annulus with exactly one boundary curve on $A$, both $V$ and $\partial A\times I$ are collars of the boundary of this surface, so an isotopy fixing $A$ carries $V$ to $\partial A\times I$ and $B$ to $A\times\{1\}$. Hence $F_{\nu(k-1)}$ and $F_{\nu(k)}$ are parallel in $N$, a contradiction.

\subsection*{Closed surfaces} Suppose now that $S$ is closed. Let $d_k$ be the degree of $f|_{S_k}\colon S_k\to F_{\nu(k)}$. We show by induction on $k$ that $\nu(k)=i$ and $d_k\neq0$. For $k=m$ this contradicts $\nu(m)=j\neq i$.

For $k=0$ the claim is the choice of $F_i'$. Suppose it holds for $k-1$. Let $A$ be the copy of $F_i$ in $\partial Q_k$ to which $S_{k-1}$ is mapped; it is a component of $\partial Q_k$. Let $\epsilon$ be the degree of $P_k\to Q_k$.

If $\epsilon=0$, then $\partial P_k\to\partial Q_k$ has degree $0$ over $A$. As $d_{k-1}\neq0$, the surface $S_k$ must also be mapped to $A$, with $d_k=\pm d_{k-1}$. So the claim holds for $k$.

We show that $\epsilon\ne0$ is impossible. In that case $\partial P_k\to\partial Q_k$ is surjective.

\begin{itemize}
\item If $S_k$ is mapped to a component $B\ne A$ of $\partial Q_k$, then $\partial Q_k=A\cup B$. Lemma~\ref{lem:cover} and Fact~\ref{fact:index}(i) give $Q_k\cong A\times I$. If $B$ is a copy of $F_l$ with $l\neq i$, then $F_i$ and $F_l$ are parallel, a contradiction. If $B$ is the other copy of $F_i$, then $N$ is obtained from $Q_k$ by gluing $A$ to $B$, so $\partial N=\emptyset$, a contradiction.
\item If $S_k$ is also mapped to $A$, then $\partial Q_k=A$. The image of $\pi_1(P_k)$ has finite index in $\pi_1(Q_k)$ and is conjugate into $\pi_1(A)$, so $\pi_1(A)$ has finite index. By Fact~\ref{fact:index}(ii), and since $\partial Q_k$ is connected, $Q_k$ is a twisted $I$-bundle over a closed non-orientable surface. That surface would embed in $S^3$, which is impossible.
\end{itemize}

This completes the proof of Theorem~\ref{thm:A}.\qed

\begin{remark}
The embedding in $S^3$ is used only to exclude twisted $I$-bundles over closed non-orientable surfaces. The argument for bounded surfaces works for arbitrary irreducible $M$ and $N$ with incompressible torus boundary.
\end{remark}

\section{Consequences for slopes and complexes}\label{sec:cor}

Let $\mu_i,\lambda_i$ be the meridian and preferred longitude of $K_i$. We identify the slope of $p\mu+q\lambda$ with $p/q\in\mathbb Q\cup\{\infty\}$.

\subsection*{Transformation of slopes} Let $f\colon M\to N$ be a proper map of degree $\delta\neq0$. Since $\lambda_1$ generates the kernel of $H_1(\partial M)\to H_1(M)$, there are integers $a,b,c$ with
\begin{equation}\label{eq:matrix}
 f_*(\mu_1)=a\mu_2+b\lambda_2,\qquad f_*(\lambda_1)=c\lambda_2,\qquad ac=\delta .
\end{equation}
The curve $x\mu_1+y\lambda_1$ is mapped to a multiple of $p\mu_2+q\lambda_2$ if and only if $(x,y)$ is proportional to $(cp,\,aq-bp)$. So a surface of slope $r$ in $N$ pulls back to surfaces of slope
\[
 r^f=\frac{cr}{a-br}.
\]

\begin{lemma}\label{lem:P}
Let $\phi\colon G(K_1)\to G(K_2)$ be an epimorphism with $\phi(\pi_1\partial M)\subset\pi_1\partial N$. Then $\phi(\mu_1)=\mu_2^{\pm1}$ and $\phi(\lambda_1)=\lambda_2^d$ for some $d\in\Z$.
\end{lemma}

\begin{proof}
As $\phi$ induces an isomorphism on $H_1\cong\Z$, we have $\phi(\mu_1)=\mu_2^{\pm1}\lambda_2^b$, and $\phi(\lambda_1)$ is null-homologous, hence a power of $\lambda_2$. Since $\mu_1$ normally generates $G(K_1)$, the element $\mu_2^{\pm1}\lambda_2^b$ normally generates $G(K_2)$. So surgery on $K_2$ along the slope $\pm1/b$ is simply connected. If $b\neq0$, this contradicts Property~P \cite{KM}.
\end{proof}

Write $K_1\succeq_dK_2$ if there is an epimorphism as in Lemma~\ref{lem:P}; reversing orientations of the peripheral curves, we arrange $\phi(\mu_1)=\mu_2$ and $\phi(\lambda_1)=\lambda_2^d$. As $N$ and $\partial N$ are aspherical, $\phi$ is induced by a proper map, whose degree is $d$. If $d\neq0$, Theorem~\ref{thm:A} applies and $r^f=dr$, with the convention $d\cdot\infty=\infty$.

\subsection*{Coexistence of closed and bounded surfaces} For a slope $r$, let $\mathcal P_K(r)\subset\Z_{\ge0}^2$ be the set of pairs $(c,b)$ such that $E(K)$ contains a reduced system consisting of $c$ closed surfaces and $b$ surfaces of slope $r$. Let $\EE_r(K)$ be the full subcomplex of $\EE(K)$ spanned by the surfaces of slope $r$. Two disjoint bounded surfaces have equal slope, and all dimensions below are finite by Kneser--Haken finiteness \cite[Corollary~9.4.8]{Ma}.

\begin{corollary}\label{cor:mono}
If $K_1\succeq_dK_2$ with $d\neq0$, then $\mathcal P_{K_2}(r)\subset\mathcal P_{K_1}(dr)$ for every slope $r$. In particular
\[
 \dim\EE_r(K_2)\le\dim\EE_{dr}(K_1)\quad\text{and}\quad\dim\EE(K_2)\le\dim\EE(K_1).
\]
\end{corollary}

\begin{corollary}\label{cor:chi}
In Theorem~\ref{thm:A} we have $-\chi(F_i')\ge|\deg(f|_{F_i'})|\cdot(-\chi(F_i))\geq-\chi(F_i)$ for all $i$ simultaneously.
\end{corollary}

\begin{proof}
For closed surfaces this is Kneser's inequality. For bounded surfaces apply it to the doubles.
\end{proof}

\subsection*{Seifert surfaces} Let $\IS(K)$ be the full subcomplex of $\EE_0(K)$ spanned by incompressible Seifert surfaces, that is, essential surfaces whose boundary is a single preferred longitude.

\begin{corollary}\label{cor:seifert}
Let $K_1\succeq_dK_2$ with $d\neq0$, and let $F_1,\dots,F_n$ be a reduced system of incompressible Seifert surfaces for $K_2$. Then $K_1$ has a reduced system $F_1',\dots,F_n'$ of incompressible Seifert surfaces with
\[
 2g(F_i')-1\ge|d|\,(2g(F_i)-1)\qquad(1\le i\le n).
\]
In particular $\dim\IS(K_2)\le\dim\IS(K_1)$.
\end{corollary}

\begin{proof}
The covering $p$ is given by the diagonal matrix with entries $1$ and $d$, so the preimage of a preferred longitude is one preferred longitude. Hence exactly one component $F_i'$ of $f^{-1}(F_i)$ has boundary, and it is a Seifert surface. Closed components of $f^{-1}(F_i)$ map to $F_i$ with degree $0$, so $\deg(f|_{F_i'})=d$ by \eqref{eq:sum}. Now use Theorem~\ref{thm:A} and Corollary~\ref{cor:chi}.
\end{proof}

\begin{example}\label{ex:74}
Let $K_2$ be the $2$-bridge knot with even continued fraction $[2a,2b]$, where $|a|,|b|\ge2$; for instance $K_2=7_4$. The two plumbings of the corresponding twisted annuli give two disjoint, non-isotopic genus-one Seifert surfaces \cite{HT}. So if $K_1\succeq_dK_2$ with $d\ne0$, then $K_1$ has two disjoint non-parallel incompressible Seifert surfaces. A knot with a unique incompressible Seifert surface does not dominate $7_4$ in this sense.

For instance, let $K_1=9_2$, the $2$-bridge knot $[8,2]$. A band with a single full twist is a Hopf band, so the two plumbings agree and $9_2$ has a unique incompressible Seifert surface \cite{HT}. Hence $9_2\not\succeq_d7_4$ for all $d\neq0$, although both knots have genus one and Alexander polynomial $4t^2-7t+4$. In this example the boundary slopes give the same conclusion: with suitable orientations they are $\{0,-8,-14\}$ for $7_4$ and $\{0,-4,-18\}$ for $9_2$.
\end{example}

\section{Pulled-back trees}\label{sec:trees}

\subsection*{Trees dual to surface systems} A \emph{$G$-tree} is a simplicial tree with a simplicial action of $G$ without inversions. It is \emph{trivial} if $G$ fixes a vertex and \emph{minimal} if it has no proper $G$-invariant subtree. For a system $\Sigma$ in $N$, the dual tree $T_\Sigma$ has the components of the preimages of $\Sigma$ and of $N\smallsetminus\Sigma$ in the universal cover as edges and vertices. Edge stabilizers are the conjugates of the groups $\pi_1(F)$, with $F$ a component of $\Sigma$. We refer to \cite{Se} for Bass--Serre theory.

\begin{lemma}\label{lem:minimal}
For a connected orientable essential surface $F$ in $N$, the tree $T_F$ is non-trivial and minimal, and $\pi_1(F)$ has infinite index in $\pi_1(N)$.
\end{lemma}

\begin{proof}
If $F$ is non-separating, $\pi_1(N)$ is an HNN extension, there is one orbit of vertices, and the stable letter is hyperbolic. If $F$ separates $N$ into $X$ and $Y$, then $\pi_1(N)=\pi_1(X)*_{\pi_1(F)}\pi_1(Y)$, and it suffices that both inclusions $\pi_1(F)\to\pi_1(X)$ and $\pi_1(F)\to\pi_1(Y)$ are proper. If, say, the first were an isomorphism, then $X\cong F\times I$ with $F=F\times\{0\}$ by Fact~\ref{fact:index}(i), and the rest of $\partial X$ lies in $\partial N$. So $F$ would be boundary-parallel. In both cases $T_F$ is unbounded with one orbit of edges, so edge stabilizers have infinite index.
\end{proof}

\begin{lemma}\label{lem:finiteindex}
Let $G$ be finitely generated, $T$ a non-trivial minimal $G$-tree and $G_0\le G$ a subgroup of finite index. Then $T$ is a non-trivial minimal $G_0$-tree.
\end{lemma}

\begin{proof}
Let $C\le G_0$ be a normal subgroup of finite index in $G$. If $C$ fixed a vertex, $G$ would have a bounded orbit and hence, acting without inversions, a fixed vertex. So $C$ is a finitely generated group acting without a global fixed point. It therefore contains hyperbolic elements, and the union of their axes is the unique minimal $C$-invariant subtree. It is $G$-invariant since $C$ is normal, so it equals $T$. Every $G_0$-invariant subtree is $C$-invariant and thus equals $T$.
\end{proof}

\subsection*{The key proposition}

The subgroup-theoretic part of the following proposition is closely related to a theorem of Moon \cite{Moon}, who studied finitely generated subgroups of infinite index in $3$-manifold groups that contain a non-trivial normal subgroup of the whole group; see also \cite[(M.8)]{AFW}. In the hyperbolic case the relevant conclusion follows from tameness. We use the action on the tree to deduce that the tree is a line.

\begin{proposition}\label{prop:line}
Let $G=\pi_1(E(K))$ with $K$ hyperbolic, and let $T$ be a non-trivial minimal $G$-tree. Suppose that the stabilizer $H$ of some edge is finitely generated and contains a non-trivial normal subgroup $R$ of $G$. Then $T$ is a line.
\end{proposition}

\begin{proof}
View $G$ as a torsion-free lattice in $\mathrm{PSL}_2(\mathbb C)$. The group $R$ is infinite, and its limit set is $G$-invariant. It is not a set of at most two points, because $G$ is non-elementary, so $R$ is non-elementary and its limit set, being a non-empty closed $G$-invariant set, is $S^2_\infty$. Hence $H$ also has limit set $S^2_\infty$.

As $T$ is non-trivial and minimal it is unbounded, so the orbit of an edge is infinite: a finite orbit would span a bounded invariant subtree. So $H$ has infinite index in $G$. A geometrically finite group with limit set $S^2_\infty$ has finite covolume, so $H$ is not geometrically finite. By the tameness theorem of Agol \cite{Ag} and Calegari--Gabai \cite{CG} and the covering theorem of Canary \cite{Ca}, a finitely generated subgroup of $G$ is geometrically finite or a virtual fibre subgroup; see \cite[Corollary~8.1]{CaS} and \cite[Theorem~4.1.2]{AFW}. Thus there are finite-index subgroups $G_0\le G$ and $L\le H$ with $L\triangleleft G_0$ and $G_0/L\cong\Z$.

The group $L$ fixes an edge of $T$, and $\Fix_T(L)$ is a $G_0$-invariant subtree because $L$ is normal in $G_0$. By Lemma~\ref{lem:finiteindex}, $\Fix_T(L)=T$. So the $G_0$-action factors through $G_0/L\cong\Z$. A non-trivial minimal action of $\Z$ on a tree is a translation of a line.
\end{proof}

\begin{proposition}\label{prop:fibre}
Let $F$ be a connected orientable essential surface in $E(K)$, with $K$ non-trivial. If $T_F$ is a line, then $F$ is a fibre of a fibration of $E(K)$ over the circle, and $\pi_1(F)$ is the commutator subgroup of $G(K)$.
\end{proposition}

\begin{proof}
Write $N=E(K)$ and $G=G(K)$. There is one orbit of edges.

Suppose that $F$ separates $N$. Then there are two orbits of vertices, and the two edges at each vertex are in the same orbit. So each vertex stabilizer contains an element interchanging these edges, and $G$ acts on the line through a surjection onto the infinite dihedral group. Abelianizing, we get a surjection $\Z\to(\Z/2)^2$, which is impossible.

So $F$ is non-separating. Then there is one orbit of vertices and, at each vertex, the two edges are the initial and the terminal edge with respect to the invariant orientation. A vertex stabilizer therefore fixes both of them, and $G$ acts by translations with kernel $\pi_1(F)$. Hence $G/\pi_1(F)\cong\Z$ and $\pi_1(F)=[G,G]$. Let $Q=N|F$, with copies $F_+$ and $F_-$ of $F$ in its boundary. Both $\pi_1(F_\pm)\to\pi_1(Q)$ are isomorphisms, so $Q\cong F_+\times I$ with $F_+=F_+\times\{0\}$ by Fact~\ref{fact:index}(i). If $F$ is closed, then $\partial Q$ would contain $F_+$, $F_-$ and $\partial N$, which is too many components. So $F$ has $b\geq1$ boundary curves, and $V=Q\cap\partial N$ consists of $b$ annuli. The closure of $\partial Q\smallsetminus F_+$ is homeomorphic to $F$, hence connected, and it contains $F_-$. So no component of $V$ has both boundary curves on $F_+$. The $b$ curves of $\partial F_+$ therefore lie on $b$ different annuli, and each component of $V$ joins $F_+$ to $F_-$. As in Section~\ref{sec:proofA}, the product structure can be chosen with $F_-=F_+\times\{1\}$ and $V=\partial F_+\times I$. So $N$ is a surface bundle over the circle with fibre $F$.
\end{proof}

\subsection*{Proof of Theorem \ref{thm:B}} Write $G_i=G(K_i)$ and $H=\phi^{-1}(\pi_1F)$. As $\phi$ is surjective, $G_1$ and $G_2$ have the same orbits and invariant subtrees in $T_F$. So $\phi^*T_F$ is a non-trivial minimal $G_1$-tree by Lemma~\ref{lem:minimal}, and $H$ is one of its edge stabilizers.

Suppose that $H$ is finitely generated. It contains the non-trivial normal subgroup $\ker\phi$ of $G_1$. By Proposition~\ref{prop:line}, $T_F$ is a line, and by Proposition~\ref{prop:fibre}, $F$ is a fibre with $\pi_1(F)=[G_2,G_2]$. A surjection $G_1\to G_2$ induces an isomorphism $G_1/[G_1,G_1]\to G_2/[G_2,G_2]$, since both groups are infinite cyclic. Hence $H=\phi^{-1}([G_2,G_2])=[G_1,G_1]$. So $[G_1,G_1]$ is finitely generated, and $K_1$ is fibred by Stallings' theorem \cite{St}, \cite[Corollary~11.7]{He}.

Conversely, if $K_1$ is fibred and $F$ is a fibre, then $H=[G_1,G_1]$ is the group of a compact surface and is finitely generated.\qed

\subsection*{Proof of Theorem \ref{thm:C}} Since $\phi$ is surjective, a $G_1$-tree is of the form $\phi^*T$ if and only if $\ker\phi$ acts trivially on it.

Suppose that $\ker\phi$ acts trivially on $T_{\Sigma'}$, and let $F'$ be a component of $\Sigma'$. Then $\ker\phi\subset\pi_1(F')$, which is a finitely generated edge stabilizer of the non-trivial minimal $G_1$-tree $T_{F'}$. By Propositions~\ref{prop:line} and \ref{prop:fibre}, $F'$ is a fibre of $E(K_1)$. The components of $\Sigma'$ are disjoint fibres. Cutting along one of them gives a product $F'\times I$ in which the others are horizontal by Fact~\ref{fact:product}, as they are not boundary-parallel. So they are all parallel.

Conversely, if $\Sigma'$ consists of parallel copies of a fibre, then $T_{\Sigma'}$ is a line on which $G_1$ acts through its abelianization. As $\phi$ is an isomorphism on abelianizations, $\ker\phi\subset[G_1,G_1]$ acts trivially.\qed

\subsection*{The comparison map}

\begin{proposition}\label{prop:map}
Let $f\colon M\to N$ be a proper map of non-zero degree inducing an epimorphism $\phi$ on fundamental groups, let $\Sigma\subset N$ be a reduced system, and let $f$ be as in Proposition~\ref{prop:normal}. Then $f$ induces a simplicial $\pi_1(M)$-equivariant map $T_{f^{-1}(\Sigma)}\to\phi^*T_\Sigma$ sending edges to edges.
\end{proposition}

\begin{proof}
Lift $f$ to a $\phi$-equivariant map $\tilde f$ of universal covers. Components of the preimage of $f^{-1}(\Sigma)$, and components of its complement, are mapped by $\tilde f$ into components of the preimage of $\Sigma$ and of its complement. This assignment preserves incidence, and by transversality the two sides of an edge go to the two sides of its image.
\end{proof}

\subsection*{Folds} Let $T$ be a $G$-tree, and let $e_1=[v,x]$ and $e_2=[v,y]$ be distinct edges with a common vertex $v$. The \emph{fold} of $e_1$ and $e_2$ is the quotient of $T$ by the smallest $G$-invariant equivalence relation identifying $e_1$ with $e_2$ linearly and fixing $v$; see \cite{BF}. If the action on the quotient has inversions, we subdivide it. This replaces the setwise stabilizer of an inverted edge by a subgroup of index two, so finite generation of edge stabilizers is not affected.

\begin{lemma}\label{lem:fold}
If all edge stabilizers of $T$ are finitely generated, then the same holds after a subdivision and after a fold.
\end{lemma}

\begin{proof}
A subdivision of a tree without inversions does not create new edge stabilizers. A fold of $T$ becomes, after barycentric subdivision, a composition of two folds of half-edges. First the halves of $e_1$ and $e_2$ at $v$ are identified, and then the remaining halves, which now share a vertex; together these generate the same equivalence relation as the original fold. In each of the two folds the common vertex and the other endpoints have different types (an old vertex and a midpoint). So we may assume that $v$ is in the $G$-orbit of neither $x$ nor $y$. Let $E_1$ and $E_2$ be the stabilizers of $e_1$ and $e_2$. The edges of the quotient are the classes of the equivalence relation on edges generated by $ge_1\sim ge_2$ for $g\in G$, and an edge stabilizer is the stabilizer of a class. Classes of edges outside $Ge_1\cup Ge_2$ are singletons.

Suppose that $e_1$ and $e_2$ are in different orbits. Consider the graph with vertex set $G/E_1\sqcup G/E_2$ and an edge joining $gE_1$ to $gE_2$ for each $g\in G$. The class of $e_1$ is the component of $E_1$, whose stabilizer is $\la E_1,E_2\ra$.

Suppose that $e_2=he_1$ with $h\in G$. Since $v$ is not in the orbit of $y$, we have $hv=v$. Consider the graph with vertex set $G/E_1$ and an edge joining $gE_1$ to $ghE_1$ for each $g\in G$. The component of $E_1$ has stabilizer $\la E_1,h\ra$.

In both cases the new stabilizer is finitely generated.
\end{proof}

\subsection*{Proof of Corollary \ref{cor:D}} The edge stabilizers of $T_{\Sigma'}$ are fundamental groups of compact surfaces, so they are finitely generated. By Lemma~\ref{lem:fold}, every tree obtained from $T_{\Sigma'}$ by finitely many folds and subdivisions has finitely generated edge stabilizers. Under the hypothesis on $K_1$ and $\Sigma$, there is a component $F$ of $\Sigma$ such that $K_1$ is not fibred or $F$ is not a fibre. The group $\phi^{-1}(\pi_1F)$ is an edge stabilizer of $\phi^*T_\Sigma$, and it is not finitely generated by Theorem~\ref{thm:B}.\qed

\begin{remark}
Bestvina and Feighn \cite{BF} showed that a morphism between trees with finite quotient graphs is a finite product of folds when the target is minimal and $G$ and the edge stabilizers of the target are finitely generated; see also \cite{Du}. Corollary~\ref{cor:D} shows that, for epimorphisms of hyperbolic knot groups, the last hypothesis fails outside the fibred case, and so does the conclusion.
\end{remark}

\section{Epimorphisms killing the longitude}\label{sec:zero}

Suppose that $K_1\succeq_0K_2$, so that $\phi(\lambda_1)=1$. Such epimorphisms exist: for example, $K\#\overline K\succeq_0K$ for every non-trivial knot $K$ with mirror image $\overline K$. For prime knots, Silver and Whitten \cite{SW2} give $8_{20}\succeq_03_1$, and Kitano and Nakae \cite{KN} construct families using extended symmetric unions. The proof of Theorem~\ref{thm:A} breaks down, since all degrees vanish. We record what remains of the argument for Seifert surfaces.

Let $F_1,F_2$ be disjoint non-parallel incompressible Seifert surfaces for $K_2$, and let $\phi$ be realized by a map $f\colon M\to N$ for which $f|_{\partial M}$ is a fibration over the meridian. As before $f^{-1}(F_1\cup F_2)$ can be made incompressible, and $f^{-1}(F_i)$ has exactly one bounded component $F_i'$, a Seifert surface for $K_1$.

\begin{proposition}\label{prop:collapse}
Suppose that $E(K_1)$ contains no closed essential surface. If $F_1'$ and $F_2'$ are parallel, then $\pi_1(Q)=\la\pi_1(F_1),\pi_1(F_2)\ra$ for a component $Q$ of $N|(F_1\cup F_2)$. Here base points are joined along the annulus $Q\cap\partial N$.
\end{proposition}

\begin{proof}
A closed component of $f^{-1}(F_1\cup F_2)$ would be parallel to $\partial M$, but such a torus separates $\partial M$ from the rest of $M$, and $F_1'$ would lie in $T^2\times I$, contradicting Fact~\ref{fact:product}. So $f^{-1}(F_1\cup F_2)=F_1'\cup F_2'$. Let $P\cong F_1'\times I$ be the product region between $F_1'$ and $F_2'$, let $P^c$ be the other one, and let $P\to Q$ and $P^c\to Q^c$ be the induced maps. In the infinite cyclic coverings, $[G_1,G_1]$ is generated by the groups of the lifts of $P^c$, because the group of each lift of $P$ is carried by an adjacent lift of $F_1'$. Hence $[G_2,G_2]$ is generated by the groups of the lifts $Q^c_k$ of $Q^c$. Now $[G_2,G_2]$ is the amalgam, along a line, of the groups $\pi_1(Q_k)$ and $\pi_1(Q^c_k)$ over the groups of the lifts of $F_1$ and $F_2$. Let $H_k\subset\pi_1(Q_k)$ be the subgroup generated by its two edge groups. The amalgam of the groups $\pi_1(Q^c_k)$ and $H_k$ embeds in $[G_2,G_2]$, contains all $\pi_1(Q_k^c)$, and meets $\pi_1(Q_k)$ in $H_k$. As it is the whole group, $H_k=\pi_1(Q_k)$.
\end{proof}

One might hope to contradict the conclusion of Proposition~\ref{prop:collapse} by homology or by finite quotients of $\pi_1(Q)$. The following shows that this never works.

\begin{proposition}\label{prop:handlebody}
Let $Q$ be a component of $N|(F_1\cup F_2)$. Then $\pi_1(Q)=\la\pi_1(F_1),\pi_1(F_2)\ra$ if and only if $Q$ is a handlebody.
\end{proposition}

\begin{proof}
The surface $\partial Q=F_1\cup(Q\cap\partial N)\cup F_2$ is connected and $\la\pi_1(F_1),\pi_1(F_2)\ra$ is the image of $\pi_1(\partial Q)$. This is all of $\pi_1(Q)$ if $Q$ is a handlebody.

Conversely, suppose that $\pi_1(\partial Q)\to\pi_1(Q)$ is surjective. Compress $\partial Q$ maximally in the irreducible manifold $Q$, and discard spheres, which bound balls. This gives $Q=W\cup X_1\cup\dots\cup X_k$, where $W$ is a compression body with $\partial_+W=\partial Q$ and $\partial X_1\cup\dots\cup\partial X_k=\partial_-W$ is incompressible in $X_1\cup\dots\cup X_k$. If some $X_i$ had two boundary components, then, as $W$ is connected, there would be a loop crossing one of them exactly once, which is impossible in $S^3$. So each $\partial X_i$ is connected. The compression body $W$ is obtained from $\partial_-W\times I$ by attaching $1$-handles (or is a handlebody if $k=0$), so for some free group $\Phi$
\[
 \pi_1(W)=\pi_1(\partial X_1)*\dots*\pi_1(\partial X_k)*\Phi,\qquad
 \pi_1(Q)=\pi_1(X_1)*\dots*\pi_1(X_k)*\Phi .
\]
The map $\pi_1(\partial_+W)\to\pi_1(W)$ is surjective, so $\pi_1(W)\to\pi_1(Q)$ is surjective. Projecting to the factor $\pi_1(X_i)$, we see that $\pi_1(\partial X_i)\to\pi_1(X_i)$ is surjective, and hence an isomorphism. By Fact~\ref{fact:index}(i), $X_i\cong\partial X_i\times I$, which has two boundary components, a contradiction. So $k=0$ and $Q$ is a handlebody.
\end{proof}

\begin{proposition}\label{prop:small}
If $E(K_2)$ contains no closed essential surface, then every component $Q$ of $N|(F_1\cup F_2)$ is a handlebody.
\end{proposition}

\begin{proof}
Decompose $Q=W\cup X_1\cup\dots\cup X_k$ as in the previous proof, and suppose that $k\ge1$. Put $X=X_1$. We claim that $\partial X$ is essential in $N$. It is incompressible in $X$. Let $D$ be a compressing disc for $\partial X$ on the other side, meeting $F_1\cup F_2$ in as few curves as possible. These curves are circles since $\partial D\subset\partial X$. As $F_1\cup F_2$ is incompressible and $N$ is irreducible, there are none. So $D\subset Q$, and a further innermost-circle argument with the surfaces $\partial X_2,\dots,\partial X_k$, which are incompressible in $X_2,\dots,X_k$, gives a compressing disc for $\partial_-W$ in $W$. This is impossible in a compression body. If $\partial X$ were parallel to $\partial N$, then $F_1$ would be an incompressible surface in $T^2\times I$ with a single boundary curve, contradicting Fact~\ref{fact:product}. So $\partial X$ is a closed essential surface, contrary to the hypothesis.
\end{proof}

If $\phi$ preserves peripheral structure and $E(K_1)$ contains no closed essential surface, neither does $E(K_2)$: a closed essential surface in $N$ gives a non-trivial action of $G(K_1)$ on a tree for which $\pi_1(\partial M)$ fixes a vertex, and a surface dual to this action can be chosen closed and essential. So in the situation of Proposition~\ref{prop:collapse} the group-theoretic condition always holds, and it provides no obstruction to $F_1'$ and $F_2'$ being parallel.

\begin{question}
Let $K_1\succeq_0K_2$. Is $\dim\IS(K_2)\le\dim\IS(K_1)$? Is $\dim\EE(K_2)\le\dim\EE(K_1)$?
\end{question}

By Silver and Whitten \cite[Corollary~2.13]{SW2}, a meridian-preserving epimorphism from the group of a non-trivial $2$-bridge knot onto a knot group never kills the longitude. So the first tests must come from other knots, such as those in \cite{KN}.

\begin{question}
Let $K_1\succeq_dK_2$ with $d\neq0$. Can the surfaces $F'$ in Theorem~\ref{thm:A} be chosen, one for each vertex of $\EE(K_2)$, so that they define a simplicial map $\EE(K_2)\to\EE(K_1)$? Can this map be chosen injective?
\end{question}

Theorem~\ref{thm:A} lifts each simplex separately, and the lifts of a vertex obtained from different simplices need not be isotopic. The epimorphisms between $2$-bridge knot groups constructed in \cite{ORS} are a natural first test, because the longitude survives by \cite[Corollary~2.13]{SW2} and the surfaces are classified in \cite{HT}.

\subsection*{Acknowledgements and use of AI} The author used the AI systems ChatGPT (OpenAI) and Claude (Anthropic) substantially in this work: in formulating the statements, in developing and checking the proofs, and in drafting the text and figures. The proofs have not been formalized or peer reviewed. The author takes full responsibility for the content.

\end{document}